\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\definecolor{inkblue}{RGB}{21,67,114}
\definecolor{slate}{RGB}{73,88,103}

\newcommand{\ind}{\mathbf{1}}
\newtheorem{theorem}{Theorem}
\newtheorem*{extensionlemma}{Extension lemma}
\newtheorem*{pathlemma}{Path lemma}
\newtheorem*{pairformula}{Pair formula}
\newtheorem{corollary}{Corollary}[section]
\newtheorem{proposition}[corollary]{Proposition}

\hypersetup{pdfauthor={Junho Yeo},pdftitle={Memory and Distinguishability in Boundary-Anchored Kempe Reconfiguration}}
\begin{document}

\title[Memory and boundary-anchored Kempe exchanges]{Memory and Distinguishability in\\ Boundary-Anchored Kempe Reconfiguration}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{22 December 2026}
\thanks{Preprint.}

\begin{abstract}
How much of a proper four-colouring must be stored to predict the boundary
of a triangulated disk after a sequence of boundary-anchored Kempe exchanges?
For each $N\ge5$ we construct an $N$-vertex disk of maximum degree
at most six with four boundary vertices. Exactly $60$ boundary
lists occur, yet predicting the final list with any fixed worst-case success above $1/60$ requires
$\tfrac{N}{2}\log_2((1+\sqrt{17})/2)+O(1)$ bits, even when the decoder
receives the entire sequence. The proof uses a storage bound for outputs
with unequal fibre sizes.

Without a degree bound, the worst-case state count for exact simulation
on $N$-vertex disks of boundary length $b$ is $24$ for $b=3$ and
$3\cdot2^{N-1}+3\cdot2^{b-1}$ for $b\ge4$. For $b\ge4$ we classify
the maximisers and determine the maximum distinguishing depth
and the number of pairs attaining it. On such a disk with
$h=N-b>0$ hidden vertices, a decoder given the initial boundary and
the entire sequence needs exactly $A=\lceil 2^{h+1}/3\rceil$
messages for exact prediction. This costs precisely $h$ bits.
The maximum distinguishing depth is $\Theta(\sqrt A)$.
\end{abstract}
\maketitle

\section{Boundary observations and memory}

Consider a four-cycle with a central vertex adjacent to all four corners.
Fix the rim colours in cyclic order as $1,2,1,2$. The centre can have
colour $3$ or $4$. From the first corner exchange $1$ and $3$ on its
two-colour component. If the centre has colour $3$, the opposite corner
changes too; if it has colour $4$, the opposite corner stays put.
The same command thus distinguishes two colourings whose boundary lists
were identical. How many such choices can a fixed boundary conceal, and how long
can two of them resist \emph{every} common sequence of commands?

\subsection*{Commands.}
Fix a finite graph, a set $B$ of vertices called anchors and a palette of labelled colours. A \emph{command} specifies an anchor and two distinct colours. In a proper vertex colouring it interchanges these colours on the component of the anchor in the subgraph they induce. If the anchor has neither colour, the command acts trivially. Each command is an involution. A \emph{word} is a finite sequence of commands, possibly empty, applied in order. We allow all commands at the anchors in $B$ and all proper colourings as initial states. The observation $O$ is the list of colours at $B$ in a fixed order. We do not identify colourings under permutations of the labels.

Kempe reconfiguration usually concerns the existence or length of a sequence of exchanges taking one colouring to another, often with no restriction on the components exchanged~\cite{short}. We ask how much information about an initial colouring suffices to predict the observation after a given word, and how long a word is needed to distinguish two colourings.

\subsection*{The observable quotient.} Two colourings are equivalent if every word gives the same final observation on both. Prepending a command shows that this relation is a congruence, so each command permutes the classes. The classes form the state set of a minimal exact simulator: a simulator can store and update the class, whereas one that merges two distinct classes must fail on a word distinguishing them~\cite{moore}. We call a graph with its anchors \emph{fully observable} if the classes are singletons. Connectivity of colourings always refers to the allowed commands.

Even if the encoder knows the word length (the horizon), there is a single length at which it must separate all distinct classes. Choose a distinguishing word for each pair of classes. At an anchor where the resulting colours differ, any command rooted there applies the same transposition to that coordinate in both runs. Repeating the command preserves the difference, so we can extend all the chosen words to the maximum of their lengths.

\subsection*{Two memory models.} The encoder receives the initial colouring and may know the horizon, but sees no letters of the word before encoding. It retains one of at most $K$ states. In the \emph{whole-word model} the decoder then receives the word in full and has unlimited workspace. In the \emph{online model} the simulator reads the commands once in order and has at most $K$ states at each step. Neither model allows further access to the initial colouring, feedback about the true state or an external record of past commands.

Both models allow knowledge of the time, fresh private coins and a shared random seed independent of the colouring and word conditional on the horizon. For each initial colouring and each fixed word, we bound the probability of error in the final observation over the random choices. We require no guarantee for the entire transcript. Storage costs $\lceil\log_2 K\rceil$ bits, excluding the transition tables.

\subsection*{Results and dependencies.}
We separate the cost of remembering the initial colouring from the time
needed to tell two colourings apart. These questions lead to two different
families of disks.

\paragraph{Storage with a fixed boundary (Sections~2--4).}
Theorems~1 and~3 below specialise the pair action and online threshold in
\cite[Theorems A and B]{control}. That paper gives an exact whole-word
formula for one ordered edge on one orbit when $q\ge4$
\cite[Theorem D]{control}. Our Theorem~2 uses only pair transitivity
on distinct states and works already for $q=3$. Its weighted extension
in Section~3.1 treats unequal output fibres: an output that has few
preimages must still be predicted reliably on \emph{each} input.

Theorem~4 constructs a single orbit of pairwise distinguishable
colourings on a quadrilateral disk of every order $N\ge5$.
The construction starts with the wheel above; its 21-vertex member
is the example in~\cite[Section 5.1]{control}. For the whole family,
any online machine with fewer states than colourings can do no better
than uniform guessing: $1/12$ for one ordered edge, $1/60$ for the
full rim. Corollary~\ref{cor:rim} gives the latter threshold.
Even a whole-word decoder saves only a bounded number of bits at fixed
success above $1/60$. The rate is for this family; we do not assert its
optimality among all quadrilateral disks of maximum degree at most six.

\paragraph{Extremal states and distinguishing words (Sections~5--7).}
The colouring bound, the weak-dual test and the multiplicities of
boundary lists are given in~\cite[Sections 1 and 7--9]{tait}.
Theorem~5 identifies the embedded maximisers directly and proves which
colourings can be distinguished. For a triangular boundary the number of
colourings can grow exponentially while the state count stays at $24$.
For $b\ge4$ the extremal counts agree. For $N>b\ge4$ on these maximisers, Theorem~6
and Section~7 reduce distinguishing words to a two-ended Chinese rings
puzzle. Attaching triangulated polygons changes the number of possible
initial lists but preserves both the maximum depth and the exact message
count conditional on an initial list, maximised over lists. Corollary~\ref{cor:known}
relates the two quantities. We do not maximise depth over all disks.

\subsection*{Common commands.}
Kempe equivalence studies reachability under changes of bichromatic
components. For example, Bonamy et al.~\cite{kempeBonamy} establish
connectivity for noncomplete connected $k$-regular graphs when $k\ge4$.
Our question concerns the diagonal action of one anchored command word
on two observable states. The pair graphs of permutation automata
provide a related viewpoint~\cite{kempeGonze,kempeACS}.
Davies~\cite[Corollary~1]{kempeDavies} characterises uniform minimality
of accessible permutation automata by primitivity. Once our action on
an orbit is known to be doubly transitive, deterministic minimality
for every nonconstant binary observation follows from this criterion.

\subsection*{Randomised computation.}
Rabin's isolated-cutpoint theorem~\cite{kempeRabin} gives deterministic
recognition with a possible increase in the number of states.
Exact state lower bounds are known for fixed-transition unary
automata~\cite{kempeMPP}. Stable probabilistic ordered branching
programs use the same updates at every level
\cite{kempeStable,kempePartial}. Here the simulator may vary its
updates with time and use a public seed. The online lower bound follows
from~\cite{control}. K\"onig, Maurer and Renner~\cite{kmr} study
storage before a random binary predicate is revealed. In our whole-word
model the command word selects a function with several possible outputs,
and we require a guarantee for each input and word.

\section{Common words on two colourings}
Throughout Sections~2 and~3, assume that $q\ge3$, that the graph
admits a proper $q$-colouring, and that the anchors $B$ induce a
connected subgraph containing an edge. Write $\Gamma$ for the
permutation group induced on the observable classes. We do not assume
planarity.

\begin{theorem}[{\cite[Theorem A]{control}, pair action}]
On each orbit of observable classes the action is doubly transitive: one common word can send any ordered pair of distinct classes in this orbit to any other. On the product of two different orbits the diagonal action is transitive.
\end{theorem}

Connectedness of the anchor graph and the definition of the observable quotient give the hypotheses of~\cite[Theorem A]{control}. Both assertions hold even for the subgroup induced by words of even length. The stronger alternating-group conclusion of~\cite{control} requires $q\ge4$.

Fix an ordered anchor edge $e=uv$ and write $\pi_e(x)=(x(u),x(v))$ for the corresponding label of a class $x$. A command at one endpoint interchanges the entries, replaces the colour at that endpoint by a colour absent from the edge, or fixes both entries. Such commands induce permutations of the $d=q(q-1)$ ordered labels. They act transitively on the labels, so on each orbit of classes all $d$ fibres have the same size.

\subsection*{Observation of one edge.} Keeping all anchor commands but observing only $\pi_e$ gives the same quotient. Indeed, every edge label occurs on every orbit, so Theorem~1 sends any two distinct classes to classes with different labels on $e$.

\section{Randomised storage}
Theorem~1 gives the collision probability for the edge labels of two distinct classes under a uniformly random group element. The following second-moment argument uses this probability rather than independence of the two images; compare~\cite{collision,guess}.

\begin{theorem}
Fix an orbit of $M$ classes for the full anchor observation and put $d=q(q-1)$. Suppose that, for each announced word length, an encoder reads the initial colouring before seeing any letters and retains one of at most $K$ states. A decoder receives this state and the entire word. The encoder and decoder may share a public seed independent of the input and word at that length and use fresh independent private coins. All persistent information about the initial colouring must pass through the retained state, with no feedback about the true state.

If the decoder predicts the final colours of one fixed ordered anchor edge with probability at least $1-\varepsilon$ for every colouring whose class lies in the orbit and every fixed word, where $0\le\varepsilon<1-1/d$, then
\[
K\ \ge\ 1+(M-1)\left(1-\frac{d}{d-1}\varepsilon\right)^2.
\]
The bound holds with unlimited decoding time and workspace. It therefore applies also to full anchor reports and to online simulators with the same initial capacity.
\end{theorem}

\begin{proof}[Proof of Theorem 2]
Use the image $H$ of even words on the orbit $X$. Choose a representative word for each element of $H$, padding by cancelling pairs of a fixed command to a common length. Announce that length. Draw an initial class $I$ uniformly on $X$, using a fixed representative of each class. Let $R$ denote the independent public seed and $S$ the retained state. Draw $g$ uniformly from $H$, independently of $(I,R,S)$, and supply its chosen word. The pointwise guarantee gives success at least $1-\varepsilon$ in this experiment.

The $d$ edge-label fibres have equal size $M/d$: the two-anchor words permute the projected labels transitively and give bijections between the corresponding fibres. Conditional on $S,R$ let $p_i=\Pr(I=i\mid S,R)$ and $z_j=\sum_{i:\pi_e(gi)=j}p_i$. For fixed $g$ the best edge decoder succeeds with probability $\max_j z_j$. By double transitivity, for $i\ne i'$ the ordered images are uniform over distinct pairs and their edge labels collide with probability $\rho=(M/d-1)/(M-1)$. Expanding the squares gives
\[
\mathbb E_g\sum_j(z_j-1/d)^2
 =\rho+(1-\rho)\sum_i p_i^2-1/d
 =\frac{d-1}{d}\frac{M\sum_i p_i^2-1}{M-1}.
\]
For each $j$, take the scalar product of $z-\mathbf1/d$ with the centred coordinate vector $e_j-\mathbf1/d$. Cauchy--Schwarz gives
\[
\max_j z_j\le 1/d+\sqrt{(d-1)/d}\,\|z-\mathbf1/d\|_2.
\]
Finally $\mathbb E_{S,R}\sum_i p_i^2\le\mathbb E_{S,R}\max_i p_i\le K/M$. Indeed for each fixed public seed the latter guessing probability is $M^{-1}\sum_s\max_i\Pr(S=s\mid I=i,R)$, at most $K/M$. Averaging and using concavity of the square root gives
\[
1-\varepsilon\le \frac1d+\frac{d-1}{d}\sqrt{\frac{K-1}{M-1}}.
\]
Since $1-\varepsilon>1/d$, squaring after subtracting $1/d$ gives the stated bound.
\end{proof}

\subsection*{Several orbits.} If $M$ now counts all classes, use the joint image of even words, again with common-length representatives. Distinct inputs in different orbits give independent uniform edge labels by the product assertion of Theorem 1. In one orbit of size $m$ the collision probability is $(m/d-1)/(m-1)<1/d$. Thus
\[
 \mathbb E_g\sum_j(z_j-1/d)^2\le(1-1/d)\sum_i p_i^2,
 \qquad K\ge M\left(1-\frac{d}{d-1}\varepsilon\right)^2
\]
by the same proof for $0\le\varepsilon<1-1/d$. No connectivity of the colouring graph is needed for this version.

\subsection{Unequal output fibres}
For a uniform initial state the full boundary lists need not be equally
likely. We adapt the reciprocal-fibre weighting used for online simulation
in~\cite[Section~3]{control} to obtain a quantitative whole-word bound.

\begin{proposition}
On one orbit of size $M$, let $f$ map the final class onto $s\ge2$ possible outputs. Write $a_j=|f^{-1}(j)|/M$. If the whole-word decoder guarantees success $\rho\ge1/s$ on $f$, then
\[
 K\ge 1+(M-1)\frac{s^2}{\sum_{j=1}^s 1/a_j}
       \left(\frac{s\rho-1}{s-1}\right)^2 .
\]
\end{proposition}
\begin{proof}
Use the same experiment and posterior $p$ as in Theorem~2. Give a correct answer weight $1/(s a_{f(gI)})$. This input-word weight has mean one, so the pointwise guarantee implies expected weighted success at least $\rho$. All probabilities below still refer to the original, unweighted experiment. Conditional on $S,R,g$, set
\[
 z_j=\sum_{i:f(gi)=j}p_i,\qquad v_j=z_j/a_j,\qquad
 t=\frac{M\sum_i p_i^2-1}{M-1}.
\]
The best conditional weighted payoff is $\max_j v_j/s$. For fixed $p$, two distinct inputs have images sampled without replacement. Thus for $i\ne i'$,
\[
 \Pr_g(f(gi)=j, f(gi')=k)=a_j\frac{Ma_k-\ind_{j=k}}{M-1}.
\]
Including the equal-input terms gives $\mathbb E_g v_j=1$ and
$\operatorname{Cov}_g(v_j,v_k)=t(\ind_{j=k}/a_j-1)$.
Write $\bar v=s^{-1}\sum_j v_j$. Subtracting the mean removes the constant term in the covariance matrix, so
\[
 \mathbb E_g\|v-\bar v\mathbf1\|_2^2
 =t\frac{s-1}{s}\sum_j\frac1{a_j},\qquad
 \max_j v_j\le \bar v+\sqrt{\frac{s-1}{s}}\,\|v-\bar v\mathbf1\|_2 .
\]
The inequality uses the centred coordinate vectors as before. Since $\mathbb E\bar v=1$ and $\mathbb E t\le(K-1)/(M-1)$ by Theorem~2, Jensen's inequality gives
\[
 s\rho-1\le\frac{s-1}{s}\sqrt{\frac{K-1}{M-1}\sum_j\frac1{a_j}} .
\]
Both sides are nonnegative. Squaring proves the claim.
\end{proof}

Equal fibres recover Theorem~2 with $s=d$. For unequal fibres the coefficient is the ratio of the harmonic to the arithmetic mean of the fibre sizes.

\subsection{An exact threshold in the online model}
Conditional on the public seed and the announced horizon, each online update depends only on the stored state, the current letter, the time and fresh coins. All persistent private information counts towards $K$. The terminal decoder uses the state, seed and time, without replaying the word. If the decoder also sees the last command, append the same cancelling pair of commands to every test. The guarantee concerns the final observation for each fixed word, with no upper bound on the horizon.

\begin{theorem}[{\cite[Theorem B]{control}, edge observation}]
On an orbit of $M$ observable classes, suppose an online simulator predicts the final colours of a fixed ordered anchor edge with probability at least $1/d+\delta$ for every input and word, for some fixed $\delta>0$. Then $K\ge M$. In particular, for a connected, fully observable system the minimum online state count equals the deterministic count for every fixed error $\varepsilon<1-1/d$.
\end{theorem}

Apply the one-orbit theorem of~\cite{control} to the edge projection, whose image has size $d$ by Section~2. A full boundary report determines the edge label, and storing the observable class suffices for the full report. The bound requires a guarantee for arbitrarily long words, even when the strategy may depend on the announced horizon. For whole-word decoders, Theorem~2 gives a lower bound that depends on the error.

\section{A fully observable family with maximum degree at most six}
A disk is a finite simple 2-connected plane graph whose bounded faces are triangles. The outer face is bounded by a cycle. We use four colours and take the vertices of that cycle as anchors. Let $\mathcal C(G)$ denote the set of labelled proper four-colourings.

\begin{theorem}
For each $N\ge5$ there exists an $N$-vertex disk $D_N$ with chordless quadrilateral boundary, no separating triangle and maximum degree at most six, such that all proper colourings are connected and pairwise distinguishable. Write $C_k$ for the number of colourings at $N=5+2k$. Then
\[
 C_0=72,\qquad C_1=216,\qquad C_{k+2}=C_{k+1}+4C_k.
\]
For any fixed $0\le\varepsilon<11/12$, the minimum number of states of an online simulator on $D_N$ equals the number of colourings. The minimum number of bits in either model is
\[
 \frac{N}{2}\log_2\left(\frac{1+\sqrt{17}}2\right)+O_\varepsilon(1).
\]
The coefficient is approximately $0.678509$. It gives the rate for this family and a lower bound on the worst-case rate among quadrilateral disks of maximum degree at most six.
\end{theorem}

\subsection{A boundary extension lemma}

Let $G$ have chordless boundary $(u,v,w,z)$. Add a vertex $y$ on the outside adjacent exactly to $u,v,w$, filling the two faces $uvy,vwy$. Call the resulting disk $G^+$, with boundary $(u,y,w,z)$. The boundary is still chordless. Each old colouring extends since $y$ has at most three neighbour colours to avoid. If two colours are allowed at $y$, changing from one to the other is a singleton boundary swap, leaving the old state unchanged.

\begin{center}
\begin{tikzpicture}[scale=.77,every node/.style={font=\small}]
\tikzset{old/.style={circle,fill=black,inner sep=1.7pt},fresh/.style={circle,fill=inkblue,inner sep=2pt}}
\foreach \shift in {0,6.6} {
 \begin{scope}[xshift=\shift cm]
  \draw[thick] (-1.8,0)--(0,.62)--(1.8,0)--(0,-1.4)--cycle;
  \draw[slate] (-1.8,0)--(0,-.36)--(1.8,0) (0,.62)--(0,-1.4);
  \node[old,label=left:$u$] at (-1.8,0) {};
  \node[old,label=right:$w$] at (1.8,0) {};
  \node[old,label=below:$z$] at (0,-1.4) {};
  \node[old,label=below right:$o$] at (0,-.36) {};
  \node[old,label=above left:$v$] at (0,.62) {};
 \end{scope}}
 \draw[->,thick] (2.7,-.2)--(3.9,-.2);
 \begin{scope}[xshift=6.6cm]
  \draw[inkblue,very thick] (-1.8,0)--(0,1.98)--(1.8,0) (0,.62)--(0,1.98);
  \node[fresh,label=above:{\color{inkblue}$y$}] at (0,1.98) {};
 \end{scope}
\end{tikzpicture}\par\vspace{\abovecaptionskip}
One extension on the wheel with centre $o$. The new anchor $y$ replaces $v$.
\end{center}
\begin{extensionlemma}
Suppose $G$ is fully observable, its state graph is connected, and each opposite boundary pair can be equally coloured in some state and differently coloured in another. Then all three properties hold for $G^+$.
\end{extensionlemma}

\subsubsection*{Lifting a move}

For each initial colouring we lift an old boundary command to at most two commands on $G^+$. The lifted word has the prescribed action on $G$, and the choice of word depends only on the colours of $u,v,w,z,y$, with ties resolved in favour of $u$ over $w$. We also need the following property: for two states agreeing on these five vertices, if the original command separates the old boundary observations, the common lift separates the new ones.

Ignore inactive actions. Write $P$ for the selected colour pair.

\begin{enumerate}
\item \textbf{At least one of $u,w$ has a colour in $P$.} If \textbf{both} $u,w$ and also $y$ are in $P$, then $u,w$ share a colour and $v$ has a colour outside $P$. Move $y$ to the fourth colour by a singleton swap. Otherwise no preparation is needed. In all cases $y$ now either lies outside $P$ or has at most one neighbour in $P$, since $v$ is adjacent to $u,w$. No old components are merged. Use the original anchor if visible. If the old anchor was $v$ and is active, use a neighbour in $\{u,w\}$ belonging to $P$. Whenever $v$ belongs to $P$, its membership in the exchanged component is equivalent to that of this neighbour. A discrepancy in whether $v$ changes must therefore also appear at a visible vertex.
\item \textbf{Neither $u$ nor $w$ has a colour in $P$.} If $v$ is in $P$, set $y$ to the other member of $P$ by a singleton action if needed. Then $y$ is a leaf at $v$ in the induced subgraph and serves as the anchor for an old action anchored at $v$. An action at $z$ can use $z$ directly. The new vertex changes exactly when $v$ changes. If $v$ is outside $P$, an active old anchor can only be $z$ and $y$ has no neighbour in $P$. Use $z$ directly.
\end{enumerate}

The choice of lift may depend on the hidden colour of $v$. We use a common lift for two states only while they agree at $v$; the observer need not recover its colour from the new boundary.

\subsubsection*{Proof of the lemma}

\textbf{Connectedness.} Lift a path between the two old restrictions using the preceding rule. Adjust $y$ by a singleton swap at the end if necessary.

\textbf{Opposite pairs.} All possibilities for $u,w$ persist since every state extends. To get $y=z$ in colour, take an old state with $v,z$ different and give $y$ the colour of $z$. To get $y,z$ different, take an old state with $u,w$ equal. At least two colours are available for $y$, so one differs from $z$.

\textbf{Observability.} Suppose first that two distinct states agree on $u,v,w,z,y$. Their restrictions to $G$ are distinct. Take an old distinguishing word and truncate it at the first difference on the old boundary. Lift its commands successively, using the same choices in both states as long as the observations agree on both boundaries. Unless the new observations differ earlier, the separation property forces them to differ at the last lifted step.

Now take distinct new states with equal new observations but possibly different colours at $v$. By connectedness drive the first to a state in which $u,w$ have different colours. Apply that same word to the second. The states remain distinct by invertibility. If the observations still agree, the three visible colours at $u,y,w$ are pairwise distinct. Their common neighbour $v$ must have the fourth colour in both states. The preceding comparison now applies. This proves the lemma. \qed

\subsection{Base and bounded-degree family}

Start from a four-cycle with a centre adjacent to all four vertices. Every opposite pair can be equal or different, as witnessed by alternating and three-colour rims. A three-colour rim forces the centre. For a two-colour rim, test one candidate centre colour by a swap from a rim vertex with that candidate. The opposite vertex changes exactly when the candidate colour is present at the centre. Thus all states are distinguishable.

For a fixed centre colour the rim uses at most three other colours. If it uses three, recolour one of the two uniquely coloured opposite vertices to match the other by a singleton exchange. All alternating rims are mutually reachable since global transpositions of the three rim colours can be implemented by swapping each active component separately from the rim. To change the centre to a prescribed colour, first arrange that colour on the rim. Swapping it with the centre colour from an occurrence on the rim interchanges the two colours on the whole induced star. This proves connectedness.

Number the rim slots cyclically $0,1,2,3$. To replace a slot, take its
vertex as $v$ in the extension lemma and put $y$ in its place on the rim.
Repeat $0,2,1,3$ for $N-5$ steps. Reversing these additions and then
peeling the wheel shows that $D_N$ is $3$-degenerate. Las Vergnas and
Meyniel~\cite{lm81} thus give unrestricted Kempe connectivity. The lemma
gives both connectivity and full observability using only rim anchors.

The centre has degree four. Each other vertex has degree three on its appearance, gains at most two edges from replacements at the neighbouring slots and one when its own slot is replaced, after which it is internal and never gains another edge. Each new triangle contains the new vertex and one of the two consecutive old rim edges, since $uw$ is absent. These are precisely the new faces. Every old bounded face remains facial, so there are no separating triangles.

For any simple triangulated disk with $N$ vertices and boundary length $b$, Euler's formula gives $|E|=3N-b-3$. If every degree is at most five, then $6N-2b-6\le5N$, or $N\le 2b+6$. For $b=4$ this restricts such disks to at most 14 vertices.

\subsection{Exact enumeration}

Count after each pair of opposite slot replacements. For each state let $i$ be the number of distinct colours on the opposite pair to be replaced next and $j$ the number on the other pair. The two sets of colours are disjoint. The base has 24 states of each type $(1,1),(1,2),(2,1)$ and none of type $(2,2)$. If $j=1$, each new vertex independently has two choices, avoiding the common colour of the other pair and the colour at its own old slot. Of the four assignments, exactly $3-i$ assign the same colour to both new vertices. If $j=2$, the two remaining colours force each new vertex to switch away from its old colour. Therefore when $i=1,j=2$ the new vertices are equal. Type $(2,2)$ is absent after every complete pair of replacements.

Let $A,B,C$ count types $(1,1),(1,2),(2,1)$ respectively, with the two pairs exchanging roles after each step. The update is

\[
(A',B',C')=(2A+C,\ 2A+3C,\ B).
\]

The relation $2A=B+C$ is invariant. Thus $C_k=A+B+C=3A$ at time $k$, and $A''=2A'+B=A'+4A$. This gives the asserted recurrence, whose characteristic roots are $(1\pm\sqrt{17})/2$. Put $\lambda=(1+\sqrt{17})/2$. The coefficient of the larger root is positive from the two initial values. For the intermediate sizes, the single step after $k$ pairs has $2A+B+2C$ colourings since each state has either one or two extensions. Since $2A+B+2C=2A+A'$, the count at $N=6+2k$ is $(2C_k+C_{k+1})/3$. It lies between $C_k$ and $2C_k$.

The binary logarithm of the state count is therefore $\tfrac12\log_2(\lambda)N+O(1)$ for this family. Theorems 2 and 3 now apply with $M=|\mathcal C(D_N)|$, $d=12$. Indexing a colouring suffices in both models. In particular, for $\varepsilon\le1/2$ even the decoder with the whole word requires $K\ge1+25(M-1)/121$ states. Its saving relative to $\log_2 M$ is less than $\log_2(121/25)$ bits before rounding. This finishes the proof of Theorem 4. \qed

\subsection{Sharp guessing threshold for the full rim}
The edge bound in Theorem~4 uses the 12 labels of an ordered edge. To determine the threshold for the full rim, we count its attainable colour lists.

\begin{corollary}[Full-rim threshold]\label{cor:rim}
Put $M=|\mathcal C(D_N)|$. For $1\le K<M$, the optimal online guarantee for the full rim is $1/60$. Even with the entire word, success $\rho\ge1/60$ requires
\[
 K\ge 1+(M-1)\frac{125}{231}\left(\frac{60\rho-1}{59}\right)^2 .
\]
Thus the bit rate in Theorem~4 holds for the full rim in both models for every fixed $0\le\varepsilon<59/60$.
\end{corollary}
\begin{proof}
After $k$ paired replacements put $x=C/A$. The relation $B=2A-C$ gives $x'=(2-x)/(2+x)$. Starting at one, $x$ stays in $[1/3,1]$. In the type order $(1,1),(1,2),(2,1),(2,2)$ the four counts are
\[
 A(1,2-x,x,0)\quad\text{after the pairs},\qquad
 A(x,0,2+x,2-x)\quad\text{after one further replacement}.
\]
Indeed, a single replacement in the first pair sends a colouring of type $(1,1)$ to two of type $(2,1)$, one of type $(1,2)$ to one of type $(2,2)$, and one of type $(2,1)$ to one each of types $(1,1)$ and $(2,1)$.

The four types allow respectively $12,24,24,24$ labelled rim lists. Colour permutations are transitive within each type, so every nonempty type realises every one of its lists equally often. At either parity there are exactly 60 attainable lists. Theorem~B of~\cite{control} applies to this surjective output on the single orbit, giving the online assertion.

For the whole-word decoder let $a_j$ be the fraction of colourings with list $j$. After paired steps,
\[
 \sum_j 1/a_j=432+\frac{3456}{x(2-x)}\le\frac{33264}{5}.
\]
After one further step the sum is
\[
 (4+x)\left(\frac{144}{x}+\frac{576}{2+x}+\frac{576}{2-x}\right)
 \le 5(432+288+576)=6480.
\]
The unequal-fibre bound applies with $s=60$ and $60^2/(33264/5)=125/231$. For each fixed $\rho>1/60$ this requires a positive fraction of $M$ states, while storing the colouring is exact. At $\rho=1/60$ a single state suffices in both models by guessing uniformly among the attainable lists for that disk.
\end{proof}

\subsubsection*{Comparison with serial encoding.}
To apply Nayak's serial encoding bound~\cite[Theorem~2.3]{nayak},
one would need to recover each bit, given the subsequent bits, with
success at least $1/2+\delta$ for some fixed $\delta>0$.
Corollary~\ref{cor:rim} uses all $60$ rim lists and applies at every
fixed success probability above $1/60$.

\section{Exact maxima for a given boundary length}
We now allow arbitrary degrees. For each $n$-vertex disk with boundary length $b$, consider the minimum number of states of a deterministic exact simulator. Let $M_b(n)$ be the maximum of this number over such disks. The number of colourings bounds the state count from above. The two counts coincide on the extremal disks for $b\ge4$ but may differ for $b=3$.

\subsection{The extremal disks}

Write $C$ for the outer cycle. Put $n=|V(G)|$, $r=n-b$, and let $P(G)$ count proper vertex colourings with four labelled colours. The suspended path $G_m$ consists of a path on $m$ vertices and two nonadjacent hubs each adjacent to every path vertex. Its outer quadrilateral passes through the hubs and the two path endpoints.

\begin{theorem}
For every $n\ge b\ge3$,
\[
P(G)\le F(n,b)=3\cdot2^{n-1}+3\cdot2^{b-1}.
\]

With the outer face specified, the equality cases are as follows.

\begin{itemize}
\item If $r=0$, every triangulated polygon attains the bound, including the triangle.
\item If $b=3$ and $r>0$, the bound is strict, with a gap of at least 12.
\item If $b\ge4$ and $r>0$, the equality disks are obtained from $G_{r+2}$ as follows. At each of its four outer edges, either attach a triangulated polygon or leave the edge unchanged. Each polygon meets the core just in its base edge and its endpoints. All other vertices of the attachments are distinct and new.
\end{itemize}

For the state count we have
\[
M_3(n)=24,\qquad M_b(n)=F(n,b)\quad(n\ge b\ge4).
\]
For $b\ge4$, the disks attaining this state bound are exactly the colouring maximisers above.
\end{theorem}

Simplicity is essential. Inside a triangle draw a second edge parallel to one side, then insert a vertex in the digon and join it to both ends. The resulting 2-connected plane multigraph has triangular bounded faces and $48>F(4,3)=36$ colourings.

\subsection{The upper bound}

Induct on $n$, starting with $P(K_3)=24$. If a chord of $C$ cuts the disk into two disks with parameters $(n_i,b_i)$, they share a single edge. Colour symmetry on its 12 ordered pairs of distinct colours gives
\[
P(G)=P(G_1)P(G_2)/12.
\]
Here $n=n_1+n_2-2$ and $b=b_1+b_2-2$. The slack in the product bound is
\[
12F(n,b)-F(n_1,b_1)F(n_2,b_2)
=\frac94(2^{n_1}-2^{b_1})(2^{n_2}-2^{b_2})\ge0.
\]
Equality holds if and only if both pieces are extremal and at least one has no interior vertex.

Suppose there is no chord and $n\ge4$. There is an interior vertex, since a polygon on at least four vertices needs a diagonal. Fix an arbitrary boundary vertex $v$. Its neighbours in the order across the bounded faces form a path $z_0\dots z_t$ whose ends are its boundary neighbours. The path is simple by simplicity of the graph. The intermediate vertices are interior by chordlessness. Moreover $t\ge2$, since otherwise the edge between the two boundary neighbours would be a chord or the entire disk would be a triangle.

The graph $H=G-v$ is connected by 2-connectivity. Deletion merges the faces at $v$ with the exterior, whose new boundary replaces $z_0vz_t$ by $z_0\dots z_t$. This boundary is a simple cycle because only its two endpoints lie on the rest of $C$. All other faces remain triangles. A cut vertex in a connected plane graph would occur more than once on some facial walk. Thus $H$ is again a disk, with parameters $(n-1,b+t-2)$.

Let $A_i$ count colourings of $H$ using exactly $i$ colours on the path. Counting extensions at $v$ gives the exact relation
\[
P(G)=P(H)+A_2-A_4.
\]
A two-coloured path is fixed by its first two colours. For each of the 12 choices, visit the bounded faces of $H$ starting with the face containing $z_0z_1$ and moving along a spanning tree of their weak dual. That dual is connected because one can join two face interiors by a curve in the open disk avoiding vertices and crossing edges transversely. At the first face and each subsequent face, at most one new vertex appears. It is adjacent to the two already coloured ends of an edge, hence has at most two choices. This bounds
\[
A_2\le12\cdot2^{n-t-2}=3\cdot2^{n-t}.
\]
Finally
\[
F(n,b)-F(n-1,b+t-2)-3\cdot2^{n-t}
=3(2^{t-2}-1)(2^{n-t}-2^{b-1})\ge0
\]
because $2\le t\le n-b+1$. This proves the bound. If the disk is chordless and equality holds, then at every boundary vertex we have $A_4=0$ and either $t=2$ or $t=r+1$. Equivalently, each boundary vertex has one interior neighbour or is adjacent to all $r$ interior vertices.

\subsection{Equality classification}

A triangulated polygon attains equality by splitting along chords down to triangles and using the product identity. For $b=3$, the symmetric group on the four colours acts freely on colourings, since fixing a coloured triangle fixes three labels and therefore the fourth. Thus $24\mid P(G)$, while $F(n,3)\equiv12\pmod{24}$ for $n\ge4$.

Suppose $b\ge4$, $r>0$ and equality holds. At every chord cut the product identity puts all interior vertices in one piece. Cutting along all boundary chords therefore leaves a single chordless disk containing all the interior vertices, with triangulated polygons attached along its boundary. For the rest of the classification let $b$ denote the boundary length of this chordless disk. By the preceding paragraph, $b\ge4$.

If $r=1$, the disk is a wheel. Its centre has four possible colours and the boundary cycle may use only the other three. The number of proper three-colourings of a cycle of length $b$ is $2^b+2(-1)^b$, obtained by taking the trace of the $b$th power of the three-by-three off-diagonal ones matrix, with eigenvalues $2,-1,-1$. Thus equality requires $4(2^b+2(-1)^b)=9\cdot2^{b-1}$, or $b=4$. This is $G_3$.

Let $r\ge2$. Call a boundary vertex universal if it is adjacent to every interior vertex. Write $e_I$ for the number of edges between interior vertices and $d_I(x)$ for the number of interior neighbours of a boundary vertex. Euler's formula gives $2b+3r-3$ edges. Counting the boundary edges, the boundary-to-interior edges and the interior edges separately gives
\[
  \sum_{x\in C}(d_I(x)-1)+e_I=3(r-1).
\]
We have $e_I<3(r-1)$, by simplicity for $r=2$ and the planar edge bound for $r\ge3$. Consequently some boundary vertex has more than one interior neighbour and is universal. Its fan contains a spanning path of the interior, so $e_I\ge r-1$. Since each universal vertex contributes $r-1$ to the sum, there are at most two such vertices.

Label each boundary edge by the interior third vertex of its incident triangle. At a nonuniversal boundary vertex both incident labels agree, since it has a single interior neighbour. At a universal vertex they differ, since they are the first and last vertices of its simple list of $r\ge2$ interior neighbours. A cyclic list cannot change just once. Thus there are exactly two universal vertices $u,v$.

Let the two boundary arcs from $u$ to $v$ have lengths $s,t$ in edges. Their edge labels are constant and different, say $A,B$. The interior part of the fan at $u$ is a spanning path from $A$ to $B$. The $b$ boundary edges, $2r$ edges from $u,v$ to the interior, $b-2$ edges from the remaining boundary vertices to their arc centres, and $r-1$ path edges exhaust the $3n-b-3=2b+3r-3$ edges given by Euler's formula.

Suppose $s,t$ are not both 2. Since $s+t\ge4$, take $s\ge3$ by symmetry. In $G-u$ give $v$ colour 0 and alternate colours 1,2 down the interior path. Let $x,y$ be the former neighbours of $u$ on the arcs of length $s,t$ respectively.

\begin{itemize}
\item If $t\ge2$, give $x$ colour 0 and $y$ colour 3.
\item If $t=1$, give $x$ colour 3 and keep $y=v$ of colour 0.
\end{itemize}

Complete the remaining arcs independently using the three colours other than their respective centre colours. A path of at least two edges over a three-colour palette admits any prescribed endpoint colours, and the only possible one-edge remainder has distinctly coloured ends. Hence all four colours occur on the fan at $u$, contradicting $A_4=0$. We conclude that $s=t=2$. The two nonuniversal boundary vertices extend the interior path at its two ends, giving exactly $G_{r+2}$.

Conversely, $G_m$ has $12\cdot2^{m-1}$ colourings with equal hubs and 24 with different hubs. For equal hubs choose their common colour, then properly colour the path with the other three. For different hubs the path alternates the remaining two colours. This gives $F(m+2,4)$. By the product identity, attaching a polygon with $j$ new vertices multiplies the count by $2^j$ and increases both $n$ and $b$ by $j$, preserving equality.

\subsection{Observability and the exact state count}

Recall that all boundary commands are allowed. At the common horizon of Section~1, an exact simulator must separate every distinguishable pair. Storing the whole colouring always suffices.

\begin{pathlemma}
For a path over any palette of at least three colours, exchanges at its left endpoint alone connect all proper colourings. Moreover, observation of the two endpoints distinguishes every pair using just these exchanges.
\end{pathlemma}

Partition the path colourings, written as words, into layers according to their last letter. We prove connectivity of every layer and of the whole graph by induction on the number of vertices. Each layer is a singleton for a one-vertex path. Two different layers are always joined by the exchange on a word alternating their two letters, chosen to end in the first layer's letter. For the induction step, deleting the fixed last letter $a$ identifies its layer with the induced graph on shorter words ending in a letter other than $a$. Indeed, a prefix exchange extends to the deleted letter exactly when it reaches the entire shorter word and changes its last letter to $a$. The remaining shorter layers are connected by induction and linked pairwise by alternating words. This proves connectivity.

To distinguish two different words, apply a common sequence of exchanges taking the first to an alternating word. The second remains different by invertibility. If endpoint observations agree, exchange the alternating pair at the left end. The right endpoint changes in the first word. It cannot change in the second, since a proper word entirely in that pair with the same first letter would be identical. This proves the lemma. With two colours, the first letter determines the whole path and the full exchange connects the two words.

In $G_m$ both hubs and both path endpoints are boundary vertices. Different hub assignments are directly visible. With the same hub assignment in two colourings, use the path lemma on the remaining palette. The hubs cannot participate in the selected exchanges. Thus all colourings are pairwise distinguishable.

A polygon attached along a boundary edge adds only observed vertices and keeps the old boundary vertices exposed. A bichromatic path between core vertices that enters an attached polygon can replace every excursion by the common edge or by staying at the same vertex. Consequently a core-anchored command restricts exactly to the corresponding command on the core. This holds for every successive command. A difference confined to the polygons is visible immediately, and every difference in the core remains distinguishable.

For $n=b$, all vertices are visible. For $n>b\ge4$, attach $b-4$ vertices to the suspended core along one edge or distribute them among the four edges. Full observability gives $M_b(n)=F(n,b)$ and shows that every colouring maximiser also maximises the state count. The converse follows from the upper bound on the number of colourings.

When $b=3$, all eligible boundary vertices for a colour pair are mutually adjacent. The updated boundary colours are therefore determined by the current three labels and the command. One colouring gives all 24 ordered boundary triples by permuting the labels. Thus every colourable triangular disk has exactly 24 classes, all of the same size. Starting with a triangle and adding vertices inside triangular faces joined to their corners gives disks realising all 24 observations at every order. This proves $M_3(n)=24$.

\subsubsection*{Online attainment.} Colourings of the suspended path with a fixed common hub colour are connected by the path lemma. To change the common colour, first arrange for the desired colour to occur on the path. A swap from a hub then acts on a connected $K_{2,k}$ comprising both hubs and all $k\ge1$ occurrences. With different hub colours a command interchanging those colours at one hub makes the hubs equal. A polygon can be built by adding ears along exposed edges. Each ear lifts a core word without merging components, and its two possible final colours are connected by a singleton swap. A triangle is connected under all label transpositions. Thus every state maximiser for $b\ge4$ has a single orbit, and Theorem~3 requires the full number of states online for $\varepsilon<11/12$. The triangular quotient on the 24 labels of an extendible triangle is likewise transitive. Hence the worst-case online state maximum equals $M_b(n)$ for $0\le\varepsilon<11/12$.

\begin{corollary}
On any disk attaining $M_b(n)$, let $R$ be the number of attainable boundary lists. Then
\[
 R=\begin{cases}
 24 & b=3,\\
 M_b(b) & n=b\ge4,\\
 60\cdot 2^{b-4} & n>b\ge4.
 \end{cases}
\]
For $1\le K<M_b(n)$ the optimal online guarantee is $1/R$ for the entire boundary and $1/12$ for one ordered edge. Both are one for $K\ge M_b(n)$.
\end{corollary}
\begin{proof}
Only the last count needs proof. In $G_{r+2}$ with equal hubs, the two path ends can take any values in the three remaining colours: a walk on $K_3$ of any length at least two can have arbitrary ends. This gives $4\cdot9$ lists. Distinct hubs force an alternating path and give $12\cdot2$ more. Each new ear doubles the number of lists. Apply~\cite[Theorem B]{control} to the single orbit, taking the attainable lists as the output alphabet, and then to the edge projection.
\end{proof}

\subsubsection*{A test on the weak dual.} Differences of four colours in $\mathbb F_2^2$ give a Tait colouring on the bounded faces with one terminal per boundary edge. The extension-count viewpoint is classical~\cite{cones}. The weak dual has cycle rank $r=n-b$ and each Tait colouring lifts to four vertex colourings~\cite[Section 9]{tait}. For $n>b\ge4$, the equality criterion of~\cite[Sections 1 and 7]{tait} and Theorem~5 therefore give an equivalent test for the state maximum: pruning ordinary leaves of the weak dual must leave the ladder $P_{r+1}\mathbin{\square}K_2$. The direct plane proof also locates the core and attachments in the embedding.

\subsubsection*{The triangular boundary.} For comparison, the maximum \emph{number of colourings} on a triangular boundary is 24 at $n=3,4$ and
\[
 2^n+12+20(-1)^n\qquad(n\ge5).
\]
In the latter range the unique maximiser is the double wheel: two nonadjacent hubs joined to all vertices of a cycle of length $m=n-2$. Equal hubs contribute $4(2^m+2(-1)^m)$ by the three-colour cycle count, and distinct hubs contribute 24 if $m$ is even and zero otherwise. The cases $n\le5$ follow from the edge count.

For $m\ge4$ this is a consequence of the closed cubic bound of Ivanov~\cite[Theorem 3.1]{ivanov}. Include the outer face in the spherical dual. It is simple, planar and cubic on $2m$ vertices, and the factor of four still applies. Except for the prism and the M\"obius ladder, the number of edge colourings is at most $3\cdot2^{m-2}$, strictly below even $2^m-2$. The M\"obius ladder is nonplanar: three opposite chords and the rim subdivide $K_{3,3}$. The prism is 3-connected, so by Whitney's uniqueness theorem its spherical embedding is unique up to reflection. Its dual is the double wheel. All triangular faces of the latter are equivalent by symmetry. Thus the maximum number of colourings grows exponentially, whereas the boundary observation still requires only 24 states.

\section{Distinguishing depth on suspended paths}
The \emph{depth} of two distinct colourings is the least length of a common word producing different observations, or infinity if no such word exists. This measures distinguishability rather than the distance between the colourings in the reconfiguration graph.

\subsection{Statement and conventions}

Let $P_m$ be the path on $m\ge2$ vertices. In Sections~6 and~7, $n$ denotes the number of rings, not the order of a disk. On $P_m$ we use proper labelled three-colourings, allow every pair of colours at either endpoint and observe both endpoint colours. On the suspended path $G_m=P_m\vee\overline{K_2}$ we use four colours. We consider two choices of anchors: the path endpoints alone, or all four boundary vertices. In both cases we observe both endpoints and both hubs.

\begin{theorem}
All three models have the same maximum depth
\[
D(m)=
\begin{cases}
0 & m=2,\\
3 & m=4,\\
2^{(m-3)/2}+m-3 & m\ge3\text{ odd},\\
3\cdot2^{(m-6)/2}+m-3 & m\ge6\text{ even}.
\end{cases}
\]
\end{theorem}
The ring count below is $n=m-2$. The disk itself has $m+2$ vertices.

\subsection{From colours to rings}

For a proper three-colour path word $w$ put
\[
S(w)=\{i\in[1,n]:w_i\ne w_{i+2}\}.
\]
Thus $S(w)=\varnothing$ if and only if $w$ alternates between two colours. Given $w_1$ and $S$, there are exactly two choices for $w_2$. Afterwards $w_{i+2}$ is $w_i$ for $i\notin S$ and the third colour for $i\in S$.

Assume $n\ge1$. The left endpoint action using the first colour and the colour distinct from the first two swaps just vertex 1, toggling ring 1. The action using the first two colours swaps the maximal alternating prefix. For $p=\min S$ that prefix has length $p+1$. The comparison at index $p$ stays unequal because the next letter is the third colour. The comparison at $p+1$, when present, flips since the letter at $p+3$ differs from that third colour and is therefore one of the swapped colours. All other comparisons are unchanged. For $p=n$ there is no next comparison, so $S$ is fixed. For $S=\varnothing$ the prefix is the whole word, so $S$ is fixed.

Thus the nontrivial ring moves toggle 1, toggle $\min S+1$ when defined, or perform the reflected moves at the right. Each legal move from $S$ lifts to an endpoint exchange from every word $w$ with $S(w)=S$. Write $d(S)$ for the distance to $\varnothing$. It is exactly the minimum number of endpoint exchanges needed to obtain an alternating word.

\begin{pairformula}
For distinct words with initially equal endpoint observations,
\[
D(x,y)=1+\min\{d(S(x)),d(S(y))\}.
\]
\end{pairformula}
Until one word alternates, an endpoint exchange changes the near colour in the same way in both words and leaves the far colour fixed. Each move is an involution, so distinctness persists. Apply a shortest sequence taking the closer word to alternation, then exchange its two colours. This final action flips the far endpoint of the alternating word. If the second word also alternates, it must use a different pair because it has the same first colour and is a different word. This proves both inequalities. The same reasoning works with only the left endpoint allowed, using the corresponding one-ended distance.

\subsubsection*{One end and the Hanoi connection.} For $k=m-1$ encode the path by $a=w_1$ and $J=\sum_{i=1}^k b_i2^{i-1}$, where $w_{i+1}-w_i=(-1)^{i-1}(2b_i-1)$ in $\mathbb Z_3$. This is a bijection, and $w_m=a+2J-\mathbf1[m\text{ even}]$ modulo three. Exchanging $a,a+1$ at the left flips the trailing ones and the first zero in $J$: the alternating prefix uses the two colours until the third first appears, and reflecting the two colours negates exactly the steps through that first exit. With no exit all bits flip. Hence $(a,J)\mapsto(a+1,J+1)$ with each coordinate reduced in its own modulus, and the other nontrivial move is its inverse. As $3$ and $2^k$ are coprime this gives a single cycle. The state-dependent forward step is not a fixed-pair command. Recording instead the missing colour on each edge, an active prefix swap changes just the first such colour in its pair, if one exists. This is the Hanoi generator rule \cite{hanoi}; this recording need not be injective.

Distance to alternation is $\min(J,2^k-1-J)$. Two different counters in the same observation class differ by at least three. For $m\ge3$, put $u=2^{k-1}$. Only $u-1$ and $u$ have distance greater than $u-2$. Thus the smaller distance is at most $u-2$, with equality for $J=u-2,u+1$. Thus the maximum depth is $2^{m-2}-1$ with one endpoint and $\Theta(2^{m/2})$ with two.

\textbf{Hub actions.} In $G_m$ different hub colours force the path to alternate the two remaining colours, hence the observation determines the colouring. A distinct pair sharing an observation must have both hubs of one common colour $H$. Until one path alternates, each of the three other colours occurs. For each such colour $a$ the $H,a$ subgraph consists of both hubs joined to all $a$-vertices and is connected. A common action involving $H$ is therefore either the identity in both states or the same global transposition in both, depending only on the observed anchor. Global relabelling preserves $S$. Actions avoiding $H$ are path actions or identities. It follows that no additional action can produce a split earlier than the pair formula. Path actions alone already attain it. Conversely every pair of three-colour words embeds with both hubs assigned the fourth colour. This establishes the pairwise equivalence and equality of the maxima.

If instead only the hubs are anchors and all four boundary vertices are observed, there are exactly 84 observable classes for $m\ge4$. Distinct hub colours give 24 individually visible states. With equal hubs, the 24 alternating states are identified by the hub colour, first path colour and missing non-hub colour. Probing a missing colour at a hub leaves the other hub unchanged, whereas probing a present one changes both. The paths using all three colours are partitioned into $4\cdot9=36$ classes by hub and endpoint colours, since every hub action is a global relabelling or identity. All nine endpoint pairs occur for $m=4,5$ up to relabelling, as witnessed by 0120, 0121, 01020 and 01201. Appending an alternating two-step return preserves endpoints and the set of colours for larger $m$.

\subsection{Exact distance}

The ordinary one-ended Chinese rings use the inverse Gray code \cite{gros}. Let $L_j$ be the one-ended Gray rank for $[1,j]$ read from the left, and $R_i$ the reflected rank for $[i,n]$ read from the right. In particular $L_0=R_{n+1}=0$. With $s_i=\mathbf1[i\in S]$,
\[
L_j=\sum_{i=1}^j 2^{i-1}(s_i\oplus\cdots\oplus s_j)
=\begin{cases}L_{j-1}&s_j=0,\\2^j-1-L_{j-1}&s_j=1.\end{cases}
\]
The reflected formula replaces $j$ by the length $n-i+1$. A legal left move within the prefix changes $L_j$ by exactly one in absolute value. Indeed toggling ring 1 flips only the low bit. If $a=\min S$ and $a+1\le j$, toggling $a+1$ complements bits $1,\ldots,a+1$. The first $a$ bits are equal and the next is opposite, so this is a unit step opposite to the ring-1 step. If only ring 1 can move within a prefix containing an occupied ring then $S\cap[1,j]=\{j\}$ and the low bit is 1. Descent to zero therefore takes exactly $L_j$ steps, independently of the suffix.

Put $b_p=\min(2p-1,2(n-p)+1)$ and $c_p=\min(2p,2(n-p))$. Define $F(S)$ as the minimum over the terms in the table whose conditions hold. We prove that $d(S)=F(S)$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Name & Value & Condition \\ \midrule
$A_j$ & $L_j+R_{j+1}$ & $0\le j\le n$ \\
$B_p$ & $L_{p-1}+R_{p+1}+b_p$ & $p\in S$ \\
$C_p$ & $L_{p-1}+R_{p+2}+c_p$ & $p,p+1\in S$ \\
\bottomrule
\end{tabular}
\end{center}

Each term is achievable. Clear the two outer intervals from their own ends. A singleton at $p$ can be shifted one place left by adding $p-1$ from the right and removing $p$ from the left, or shifted right by reflection. Removing it at the nearer end costs $b_p$ in total. From the adjacent pair $p,p+1$, either ring can first be removed, giving cost $c_p=1+\min(b_p,b_{p+1})$. This proves $d\le F$.

\textbf{Lower bound.} For a left move $S\to T$ toggling $r$, we bound $F(S)$ by each available term at $T$ plus one. Let $a=\min S$ if defined. We use $|b_p-b_{p+1}|\le2$, $|c_p-b_i|\le1$ for $i=p,p+1$, and $2u\le2^u$ for integers $u\ge1$.

\begin{itemize}
\item For $A_j(T)$, if $r\le j$ use $A_j(S)$. If $r=1>j=0$, use $B_1(S)$ when $1\in S$ and $A_0(S)$ otherwise, since adding a leading occupied ring increases the suffix rank.
\item Otherwise $r=a+1>j$. If $a>j$, put $u=n-a$. Then $A_j(T)=R_a(T)=2^u+R_{a+1}(S)$ by the reflected recurrence, since $a$ is present and $a+1$ toggles. Hence $B_a(S)-A_j(T)=b_a-2^u\le1$. If $a=j$, write $U=R_{a+2}(S)$. Then $A_j(T)\ge 2^a-1+U$. Use $C_a(S)$ when $a+1\in S$, and $B_a(S)$ otherwise. Both are at most $U+2a\le U+2^a$.
\item For $B_p(T)$, if $r<p$ use $B_p(S)$. If $r=p=1$ use $A_0(S)$. If $r=p>1$ then $a=p-1$ and $p$ is inserted. Use $B_{p-1}(S)$, whose excess is $b_{p-1}-b_p-(2^{p-1}-1)\le1$. If $r>p$, necessarily $a=p$ and $r=p+1$. Use $C_p(S)$ when $p+1\in S$, with excess $c_p-b_p\le1$. Otherwise use $B_p(S)$ since $R_{p+1}$ increases on insertion.
\item For $C_p(T)$, if $r<p$ use $C_p(S)$. When $r=p$ use $B_{p+1}(S)$, and when $r=p+1$ use $B_p(S)$. The excess is respectively $b_{p+1}-c_p$ or $b_p-c_p$, at most one. A larger $r$ is impossible because ring $p$ would already be occupied in $S$.
\end{itemize}

Every left move reverses by a left move. Reflection interchanges the two ends and preserves $F$, so $F$ is 1-Lipschitz on every edge. Since $F(\varnothing)=0$, this proves $d\ge F$ and hence equality.

\subsection{Eccentricity of the empty set}

Write $E_n=\max_S F(S)$. The small values are $E_1=1,E_2=2$, attained uniquely by $\{1\}$ and $\{1,2\}$, respectively.

\subsubsection*{Odd length $n=2h+1\ge3$}

Set $K=2^{h-1}$, $x=L_{h-1}$, $y=R_{h+3}$. Both ranks are in $[0,K-1]$. Put $E=2K+2h-1$. For each pattern on rings $h,h+1,h+2$, up to reflection, the rank recurrence gives the following upper bounds on the average of the indicated terms.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pattern & Terms & Average at most \\ \midrule
000 & $A_h$ & $2K-2$ \\
010 & $B_{h+1}$ & $E$ \\
100 & $B_h$ & $E-2$ \\
110 & $C_h$ & $E-1$ \\
101 & $B_h,B_{h+2}$ & $E-1$ \\
111 & $C_h,C_{h+1}$ & $E$ \\
\bottomrule
\end{tabular}
\end{center}

For example the 111 terms are $x+2K-1-y+2h$ and $y+2K-1-x+2h$. The minimum never exceeds their average.

For attainment take either $S_1=\{h,h+1,h+2\}$ or $S_2=\{h-1,h+1,h+3\}\cap[1,n]$. In $S_1$ the possible split costs are $6K-1,4K-1$, both at least $E$ since $K\ge h$. The outer $B$ terms and both $C$ terms equal $E$, and the centre $B$ term is larger. For $S_2$ with $h\ge2$ the split costs are $13K-1,4K-1$. Its middle $B$ term equals $E$ and both others are $3K+2h-3\ge E$. There is no $C$ term. For $h=1$ the singleton $S_2=\{2\}$ has $F=3=E$. Thus $E_n=2^h+2h-1$ with at least two maximisers.

\subsubsection*{Even length $n=2h\ge4$}

Set $K=2^{h-2}$, $x=L_{h-2}$, $y=R_{h+3}$. Both ranks are in $[0,K-1]$. Put $Q=L_{h-1}$, $P=R_{h+2}$, so $Q$ is $x$ or $2K-1-x$ and $P$ is $y$ or $2K-1-y$. Put $E=3K+2h-2$. The table lists the patterns on rings $h-1,h,h+1,h+2$ up to reflection, with $*$ denoting either bit.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pattern & Terms & Average at most \\ \midrule
\texttt{111*} & $C_{h-1},C_h$ & $E$ \\
0110 & $C_h$ & $2K+2h-2$ \\
\texttt{*101} & $B_h,B_{h+2}$ & $E-1$ \\
\texttt{*100} & $B_h$ & $E-1$ \\
\texttt{000*} & $A_h$ & $3K-2$ \\
1001 & $B_{h-1}$ & $3K+2h-5$ \\
\bottomrule
\end{tabular}
\end{center}

For \texttt{111*} the two costs are $x+4K-1-P+2h-2$ and $2K-1-x+P+2h$. For \texttt{*101} they are $Q+2K-1-y+2h-1$ and $4K-1-Q+y+2h-3$. Each pair gives the displayed average. The other rows follow by the bounds on $x,y,Q,P$.

Take $S_3=\{h-2,h,h+1,h+2\}\cap[1,n]$ or its distinct reflection. The left ranks at successive occupied positions are $K-1,3K,5K-1,11K$. The right ranks from right to left are $2K-1,2K,6K-1,26K$. When $h=2$ drop the first left and last right entries, since position zero is absent. The split costs are at least $5K\ge E$ since $K\ge h-1$. The $B$ terms in increasing position order are $6K+2h-6$ (only for $h\ge3$), $E$, $5K+2h-2$, $5K+2h-4$. Both $C$ terms equal $E$. Thus $E_n=3\cdot2^{h-2}+2h-2$ with at least two maximisers.

\subsection{Depth and small cases}

For $n\ge3$, fix the first colour and choose the two different maximising ring sets above. Each has two word lifts. Among four distinct words, two have the same last colour. The pair formula gives $D=1+E_n$, which is also an upper bound. At $n=2$ the ring set $\{1,2\}$ has distance two and lifts to 0120 and 0210 at fixed first colour 0, so $D(4)=3$. At $n=1$ two words with identical endpoints differ only when both alternate, giving $D(3)=1$, strictly below $1+E_1$. At $m=2$ both path vertices are observed. Substitution yields the stated formula for every $m\ge2$.

\section{Deepest pairs on disks of maximum state count}
To count the colouring pairs of maximum depth, we first classify the ring sets farthest from $\varnothing$ and then count their lifts with prescribed endpoint colours.

\begin{proposition}
Write $n$ for the number of rings, $n\ge3$. The number of maximisers of $d$ is
\[
1+2^{\lfloor(n-3)/2\rfloor}.
\]
\end{proposition}
On a fixed interval, the Gray rank is a bijection onto consecutive integers starting at zero: successive differences of the suffix-parity bits recover the ring bits. By the rank recurrence, extending the interval cannot decrease the rank.

\subsubsection*{Odd $n=2h+1$}

Let $K=2^{h-1}$, $x=L_{h-1}$, $y=R_{h+3}$. The centre is $h,h+1,h+2$. Equality holds exactly in either of the following cases.

\begin{itemize}
\item The centre is 010 and $x=y=K-1$.
\item The centre is 111 and $x=y$.
\end{itemize}

All other rows of the odd table give strict inequalities. In 010 equality requires $x+y+2h+1=E$, so both ranks are maximal. This gives the set $S_2$ of Section~6. In 111 the two $C$ terms have average $E=2K+2h-1$, so equality forces them to coincide, giving $x=y$.

For sufficiency in 111, $L_h=2K-1-x$, $R_{h+1}=2K+x$, $R_h=6K-1-x\ge5K$. Reflection interchanges equal ranks. Check the terms on the left and at the centre.

\begin{itemize}
\item $A_h=4K-1\ge E$ since $K\ge h$. Earlier splits cost at least $R_h$.
\item $B_h=E+2x$ and $B_{h+1}=2(2K-1-x)+2h+1\ge E$. Earlier singleton terms cost at least $R_h$.
\item $C_h=E$. If $C_{h-1}$ exists then $x\ge1$, hence its cost is at least $R_{h+1}+2h-2\ge E$. Earlier pair terms cost at least $R_h$.
\end{itemize}

There are $K$ choices in 111 and one in 010.

\subsubsection*{Even $n=2h$}

Let $K=2^{h-2}$, $Q=L_{h-1}$ and $P=R_{h+2}$. Equality holds exactly when rings $h,h+1$ are both occupied and
\[
Q+P=3K-2.
\]
Indeed, the even table is strict except for the \texttt{111*} row or its reflection. In that row $C_h$ must attain the average $E=3K+2h-2$, giving the stated identity.

Conversely the identity forces both ranks to lie in $[K-1,2K-1]$. We have $R_{h+1}=K+1+Q$, $R_h=4K+P\ge5K-1$ and $L_h=K+1+P$. Also $R_{h-1}\ge5K$. To see the last bound, if ring $h-1$ is occupied then $R_{h-1}\ge8K$ by the top rank bit. Otherwise $Q\le K-1$, so $P=2K-1$ and $R_{h-1}=R_h=6K-1$. Since $K\ge h-1$, $5K\ge E$. On the left and at the centre we obtain the following bounds, with reflection handling the rest.

\begin{itemize}
\item $A_h=5K$, $A_{h-1}=7K-2$, and all earlier splits cost at least $R_{h-1}$.
\item $B_h=K+2Q+2h\ge E$. If $B_{h-1}$ exists then its cost is at least $5K-1+2h-3\ge E$. Earlier singleton terms cost at least $R_{h-1}$.
\item $C_h=E$. If $C_{h-1}$ exists then $L_{h-2}=2K-1-Q$, giving $C_{h-1}=E$. If $C_{h-2}$ exists then $h\ge3$ and $K\ge2$, so its cost is at least $5K-1+2h-4\ge E$. Earlier pair terms cost at least $R_{h-1}$.
\end{itemize}

Thus every $Q$ from $K-1$ through $2K-1$ gives a unique maximiser. Their number is $K+1$.

\subsubsection*{Consequence for the colouring problem}

For $n\ge3$, two distinct three-colour words attain maximum depth if and only if they agree at both endpoints and each projects to a maximising ring set. The same criterion applies on $G_m$ when the two hubs have one common colour in both colourings. At a fixed first colour, each of the $K+1$ maximising sets has two lifts. Among these $2(K+1)$ words at least two have the same last colour.

\subsubsection*{Counting all pairs of maximum depth}

Fix the first colour, identify the three path colours with $\mathbb Z_3$, and put $M=K+1$. Among words at maximum ring distance let $(a_0,a_1,a_2)$ count those with last minus first colour $0,1,2$ respectively. Put $Z=\lfloor (M+1)/3\rfloor$. Then
\[
(a_0,a_1,a_2)=
\begin{cases}
(2Z,M-Z,M-Z) & n=2h+1,\\
(2M,0,0)& n=2h\quad h\text{ even},\\
(0,M,M)& n=2h\quad h\text{ odd}.
\end{cases}
\]
For $n\ge3$ the number of unordered pairs of distinct colourings at maximum depth is therefore $3\sum_{i=0}^2\binom{a_i}{2}$ on the three-colour path and $12\sum_{i=0}^2\binom{a_i}{2}$ on the four-colour suspended path.

To prove the formula, put $k=n+1$ and encode the $k$ edge differences by bits $b_i$ satisfying
\[
w_{i+1}-w_i=(-1)^{i-1}(2b_i-1)\pmod3.
\]
Ring $i$ is occupied exactly when $b_i\ne b_{i+1}$. The two lifts at a fixed first colour correspond to complementary bit strings, so their endpoint differences are opposites. Choose $b_{h+1}=0$ for one lift. Its first $h$ bits, read with bit 1 least significant, represent $L_h$ by suffix parity.

For odd $n=2h+1$, both families of extremisers are symmetric ring strings with the central ring occupied. Reading outward from the centre, $b_{k+1-i}=1-b_i$. Since $k$ is even, opposite edges have equal differences. The endpoint difference is twice the sum on the first $h+1$ edges, which modulo 3 equals
\[
2(2L_h-\mathbf1[h\text{ even}])\equiv L_h+\mathbf1[h\text{ even}].
\]
Here $2\equiv-1$ modulo 3. The 111 family has $L_h=2K-1-x$ and the 010 case has $L_h=K-1$. This produces each integer in $[K-1,2K-1]$ once. For odd $h$, $K\equiv1\pmod3$, so $(K+2)/3$ of these integers are multiples of 3. For even $h$, $K\equiv2\pmod3$, so $(K+1)/3$ of them are 2 modulo 3. Both counts give $Z=\lfloor(M+1)/3\rfloor$. Each zero contributes two lifts at difference zero, and every other integer contributes one lift at each nonzero difference.

For even $n=2h$, $k$ is odd. Each of the outer groups of $h$ bits can be read from its own end with the same alternating signs. Consequently $\sum_i2^{i-1}b_i\equiv L_h+R_{h+1}=5K\pmod3$. The central bit is zero. The sum of all edge differences equals $2\cdot5K-1\equiv K-1\pmod3$, zero for even $h$ and nonzero for odd $h$. This proves the other rows and hence the pair counts.

\subsection{Attaching triangulated polygons}
\begin{proposition}
Let $H$ be obtained from a disk $G$ by gluing triangulated polygons along outer edges, with disjoint sets of new vertices. Two distinct colourings of $H$ that agree on its boundary have the same depth as their restrictions to $G$, including the case of infinite depth.
\end{proposition}

\begin{proof}
A core-anchored word projects to exactly the same word on $G$, because excursions through a polygon can be shortened to the common edge or erased. All core boundary vertices remain visible. This gives the upper bound.

For the converse consider one command, as long as both observations agree. If its anchor is in an attachment, look at the two-colour component there, stopping at the common edge. Its colours and all of its vertices are visible. If it misses both ends, the command does nothing to the core. Otherwise it acts on the core as a command anchored at a reachable end. When both ends are reachable they are already in the same component of the core. Thus the same projected command works on both colourings. A core anchor simply projects to itself.

If the resulting core boundary colours agree, so do the resulting colours on every attachment. Indeed the changed ends of each common edge are detectable by comparing their colours before and after the move. The changed vertices of the polygon are exactly those reachable in its old two-colour subgraph from a changed end or from the active anchor if it lies in that polygon. All these data agree. The first split on $H$ must therefore also be a core split. Project the common word until that split and omit idle steps. The resulting common word on $G$ is no longer than the original. Given the original word, each projected step uses only the common boundary colours before that step.
\end{proof}

\begin{corollary}[Depth under attachments]\label{cor:attachments}
If $N>b\ge4$, every $N$-vertex disk attaining the maximal state count $M_b(N)$ has the same maximum depth
\[
D(N-b+2).
\]
\end{corollary}
Here $D$ is the function in Theorem~6, so the exponential term depends on the number $N-b$ of hidden vertices. For the lower bound, extend both members of a deepest core pair identically on each polygon, starting at the attachment edge and adding ears. When $N=b$ all vertices are visible and the maximum depth is zero.

If $p_m$ denotes the number of unordered deepest distinct pairs in the suspended disk on $m+2$ vertices, the corresponding count on every state maximiser with $N>b\ge4$ is
\[
2^{b-4}p_{N-b+2}.
\]
More generally, the number of unordered pairs at each positive finite depth is multiplied by $2^{b-4}$. Every ear supplies two choices after its base edge is fixed. A positive-depth pair must use identical choices, and conversely both common choices preserve its depth. The small values are $p_3=p_4=12$, obtained by taking the repeated endpoint colour on the three-vertex path, or the two lifts of the full two-ring set on the four-vertex path, and choosing the common hub colour. For $m\ge5$ the lift counts above give $p_m$. These formulas concern disks maximising the state count. Maximising the depth of distinguishable pairs over all disks is a separate problem.

\subsection{Counting all pairs of positive depth}
For $N>b\ge4$, write $t=N-b+1$ and $L=2^{b-4}$. The $60L$ possible initial observations on a maximiser have unequal numbers of extensions. The $24L$ lists with distinct hubs have one each. For equal hubs the path is a walk of length $t$ on $K_3$. Its adjacency matrix has eigenvalues $2,-1,-1$, with the constant vector spanning the first eigenspace. Thus the $12L$ lists with equal path ends and the $24L$ with unequal ends have respectively
\[
 u=\frac{2^t+2(-1)^t}{3},\qquad v=\frac{2^t-(-1)^t}{3}
\]
extensions per list. Each prescribed ear colour leaves the old multiplicity unchanged. These three types agree with the ladder calculation of~\cite[Sections 8 and 9]{tait}. Since all colourings are distinguishable, the unordered pairs of positive depth are exactly the pairs within these lists. Their total is
\[
 12L\binom u2+24L\binom v2=2^{b-3}(2^t-1)(2^t-2).
\]
For $N=b$ all $\binom{M_b(b)}{2}$ pairs have depth zero. For a colourable triangular disk each of the 24 classes has $a=P(G)/24$ members. Exactly $24\binom a2$ pairs of distinct colourings have infinite depth and all other pairs have depth zero. Distinct \emph{classes} are already separated by the empty word.

\subsection{When the initial boundary is known}
A decoder might already know the colours on the rim before any commands
arrive. Give it that list for free, in addition to the encoder's message
and the entire word. Count only the possible messages, not the workspace
used for decoding. The encoder knows the list from the colouring.

\begin{corollary}[Known initial boundary]\label{cor:known}
On a state maximiser with $N>b\ge4$, put $h=N-b$, $M=M_b(N)$ and
$A=\lceil 2^{h+1}/3\rceil$. The least number of messages for exact
prediction of the full boundary, or even of one fixed ordered boundary
edge, is $A$, so exact prediction costs precisely $h$ bits. For worst-case edge success $\rho>1/12$ one needs
\[
 K\ \ge\ \frac{A}{M}\left[1+(M-1)
              \left(\frac{12\rho-1}{11}\right)^2\right].
\]
Thus at any such fixed success the cost is $h+O_\rho(1)$ bits.
The maximum distinguishing depth is $\Theta(\sqrt A)$ as $h$ grows,
uniformly in $b$.
\end{corollary}

\begin{proof}
By the list multiplicities in~\cite[Sections 8 and 9]{tait},
recalled in Section~7.2, the largest list fibre has size
$\max\{1,u,v\}=\lceil 2^{h+1}/3\rceil$. For $h=1,2$ the sizes are $2,3$, respectively.
Since $2^{h-1}<A\le2^h$, indexing a colouring within its fibre
uses exactly $h$ bits in the worst case.
By the online attainment argument in Section~5, the suspended core is
connected under the allowed commands, and each added ear lifts the core
moves and permits a singleton swap between its two extensions.
Thus all $M$ colourings lie in one orbit; by Theorem~5 and full
observability they represent $M$ distinct classes.
For necessity, choose the initial state
uniformly in a largest fibre in the experiment of Theorem~2. The free
list is now constant. The random even word still acts on the \emph{whole}
orbit of $M$ states, so the collision identity is unchanged. Only the
guessing bound changes: the posterior $p$ is supported on $A$ states and
$\mathbb E\sum_i p_i^2\le\mathbb E\max_i p_i\le K/A$.
Consequently
\[
 12\rho-1\le 11\sqrt{\frac{MK/A-1}{M-1}} .
\]
This gives the claimed bound and yields $K\ge A$ at $\rho=1$.
Theorem~6 and Corollary~\ref{cor:attachments} give depth $D(h+2)$. This is $1,3$ for $h=1,2$, respectively. For $h\ge3$ it is
$h-1+2^{(h-1)/2}$ for odd $h$ and $h-1+3\cdot 2^{(h-4)/2}$
for even $h$. Dividing by $\sqrt A$ gives limiting ratios
$\sqrt3/2$ and $3\sqrt{3/2}/4$, respectively.
\end{proof}

\subsection{A numerical example}

Adding three ears to $G_{18}$ changes $(N,b)$ from $(20,4)$ to
$(23,7)$ but leaves $h=16$. The state count grows eightfold while
the largest fibre and maximum depth stay fixed.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & $G_{18}$ & After the attachments \\ \midrule
Minimum number of exact states & 1,572,888 & 12,583,104 \\
Exact messages with the initial list & 43,691 & 43,691 \\
Attainable boundary lists & 60 & 480 \\
Pairs of positive depth & 34,358,951,940 & 274,871,615,520 \\
Maximum distinguishing depth & 207 & 207 \\
Unordered pairs at that depth & 100,620 & 804,960 \\
\bottomrule
\end{tabular}
\end{center}

For $G_{18}$, partition refinement checks the state count, maximum
depth and deepest-pair count. The list and positive-depth counts
follow from Section~7.2. The last column uses the attachment argument;
the computational tests of attachments use smaller cores.

\section{Open questions and verification}
What is the maximum distinguishing depth on $D_N$? Is the rate in
Theorem~4 optimal in the worst case for disks with quadrilateral
boundary and maximum degree at most six? The common-length blocks
can be long, leaving the memory cost for short words open.

\subsection*{Finite checks.} Independently of the proofs, the code
recomputes boundary actions on $D_N$ for $5\le N\le21$ and suspended
disks through $m=18$. Breadth-first search checks all $524{,}286$ ring
states of lengths 1 through 18. Further checks cover ordered pairs
on the observable quotient (including a two-orbit example), unequal
fibres, the 60 rim lists, largest fibres and positive-depth totals.

\subsection*{Proof materials}
The Lean proof of Theorem~5's count assumes chord cuts, neighbour
paths after boundary deletion and, for chordless pieces, cyclic orders,
the Euler edge count and the planar bound on interior edges. The quotient
proof also uses ear additions. Section~5 derives these data from a plane
embedding outside Lean. At equality one removes the attached polygons
by deleting ears in reverse order, preserving the shared edges.

The supplementary Lean module \texttt{Kempe.Unequal} proves the
unequal-fibre bound of Section~3.1 for finite group actions, including
announced lengths with a common-length test. Its \texttt{rim\_bound}
derives the coefficient $125/231$ assuming $60$ outputs and
$\sum_j1/a_j\le33264/5$. Section~4.4 verifies these hypotheses for the
disk family in prose. Guesses outside the attainable image may be replaced
by any attainable list without reducing success. The family-level
application to errors below $59/60$, the boundary-list and positive-depth
totals, the initial-list storage corollary and the sharper triangular
colouring maximum are written deductions, not kernel-checked conclusions.

\paragraph{Use of AI tools.}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.

\renewcommand{\bibliofont}{\normalfont\small\raggedright}
\bibliographystyle{amsplain}

\end{document}